\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=24mm,top=23mm,bottom=24mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{capt-of}
\usepackage[hidelinks,unicode]{hyperref}

\hypersetup{pdftitle={Counterexamples to the Erd\H{o}s--Hajnal conjecture},
  pdfsubject={Counterexamples for long cycles and almost all trees},
  pdfauthor={Tianyue Dai, Jie Ma, Yanmohan Wang, Ziyuan Zhao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{construction}[theorem]{Construction}
\theoremstyle{plain}
\newcounter{condition}
\renewcommand{\thecondition}{(\roman{condition})}
\newcounter{conclusion}
\renewcommand{\theconclusion}{(\alph{conclusion})}
\newcommand{\EH}{Erd\H{o}s--Hajnal}

\newcounter{adjacency}
\renewcommand{\theadjacency}{(\alph{adjacency})}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}

\tikzset{
  point/.style={circle,draw=black,fill=white,inner sep=0pt,minimum size=4.5pt},
  stone/.style={circle,draw=black,fill=black,text=white,inner sep=0pt,
    minimum size=11pt,font=\sffamily\bfseries\scriptsize},
  moveArrow/.style={-{Stealth[length=4.3pt]},line width=.48pt},
  edge line/.style={line width=.5pt,line cap=round}
}
\newcommand{\cycleframe}[4]{%
  \begin{scope}
    \pgftransformxshift{#1cm}
    \foreach \i in {0,...,6} {
      \coordinate (p\i) at ({90-360*\i/7}:0.80);
    }
    \draw[edge line] (p0)--(p1)--(p2)--(p3)--(p4)--(p5)--(p6)--cycle;
    \foreach \i in {0,...,6} \node[point] at (p\i) {};
    \node[stone] at (p#2) {1};
    \node[stone] at (p#3) {2};
    \node[stone] at (p#4) {3};
  \end{scope}%
}
\newcommand{\treeframe}[4]{%
  \begin{scope}
    \pgftransformxshift{#1cm}
    \coordinate (o) at (0,0);
    \foreach \i/\ang in {1/135,2/45,3/-45,4/-135} {
      \draw[edge line] (o)--++(\ang:0.88) coordinate (b\i);
      \path (o)--(b\i) node[point,midway] {};
      \node[point] at (b\i) {};
    }
    \node[point] at (o) {};
    \node[stone] at (b#2) {1};
    \node[stone] at (b#3) {2};
    \node[stone] at (b#4) {3};
  \end{scope}%
}
\newcommand{\email}[1]{\href{mailto:#1}{\texttt{#1}}}
\begin{document}
\begingroup
\renewcommand{\thefootnote}{\fnsymbol{footnote}}

\begin{center}
  {\LARGE\bfseries Counterexamples to the \EH\ conjecture\par}
  \vspace{12pt}
  {\large Tianyue Dai\footnote{\raggedright School of Mathematical Sciences,
    Peking University, Beijing 100871, China.
    \email{2600010764@stu.pku.edu.cn}.}\qquad
  Jie Ma\footnote{\raggedright School of Mathematical Sciences, University of
    Science and Technology of China, Hefei, Anhui 230026, China,
    and Yau Mathematical Sciences Center, Tsinghua University,
    Beijing 100084, China. \email{jiema@ustc.edu.cn}.}\qquad
  Yanmohan Wang\footnote{\raggedright Institute for Interdisciplinary Information
    Sciences, Tsinghua University, Beijing 100084, China.
    \email{wymh25@mails.tsinghua.edu.cn}.}\qquad
  Ziyuan Zhao\footnote{\raggedright School of Mathematical Sciences, University
    of Science and Technology of China, Hefei, Anhui 230026, China.
    \email{zyzhao2024@mail.ustc.edu.cn}.}\par}
\end{center}
\endgroup
\setcounter{footnote}{0}

\begin{abstract}
The \EH\ conjecture asserts that for every graph $H$, there exists a constant $\varepsilon>0$ such that every $n$-vertex graph with no induced copy of $H$ contains a clique or an independent set of size at least $n^\varepsilon$.
In this paper, we disprove the conjecture for every cycle of length at least seven and for almost all trees.
\end{abstract}

\section{Introduction}
Throughout this paper, a graph is \emph{$H$-free} if it contains no induced copy of $H$. 
The following famous conjecture of Erd\H{o}s and Hajnal~\cite{EH77,EH89} dates back to 1977. 

\begin{conjecture}[\cite{EH77,EH89}]\label{conj:eh}
For every graph $H$, there exists a constant $\varepsilon>0$ such that every $n$-vertex $H$-free graph contains a clique or an independent set
of size at least $n^\varepsilon$.
\end{conjecture}

\noindent For general $H$, Erd\H{o}s and Hajnal~\cite{EH89} proved a lower
bound of $\exp(c\sqrt{\log n})$, where $c>0$ depends only on $H$.
Buci\'c, Nguyen, Scott and Seymour~\cite{BNSS} improved this to
$\exp(c\sqrt{\log n\log\log n})$.
Conjecture~\ref{conj:eh} holds for the five-cycle~\cite{C5} and for
all paths~\cite{HZZ,Nguyen}. A polynomial bound is also known if
one excludes both a fixed forest and its complement~\cite{Pure},
or all induced cycles of length at least a fixed integer together
with their complements~\cite{BBT}.

In this paper we disprove Conjecture~\ref{conj:eh}. Our construction
works simultaneously for a family of forbidden graphs $H$ that
includes all cycles of length at least seven and almost all trees. 

Before stating our main result, we introduce some basic concepts and notation.
We write $\omega(G)$ and $\alpha(G)$ for the clique number and independence number of a graph $G$, respectively. 
We regard a \emph{token} as a status that can be assigned to a vertex of a graph. A vertex is said to be \emph{occupied} if it is assigned a token and \emph{unoccupied} otherwise. 
We now introduce the \emph{token sliding rule} (see~\cite{HD,Nishimura}), which plays a central role in our argument.
Initially, we assign three distinct tokens to three pairwise nonadjacent vertices of a graph $H$, one token per vertex. A \emph{slide} reassigns a token from its current vertex to an adjacent unoccupied vertex so that the three occupied vertices remain independent. 
We say that $H$ \emph{admits a rotation} if there exist three pairwise nonadjacent vertices $x_1,x_2,x_3$ of $H$ such that a sequence of slides moves the three distinct tokens initially at $x_1,x_2,x_3$ to $x_2,x_3,x_1$, respectively.
Our main result now can be stated as follows.

\begin{theorem}\label{thm:main}
For every sufficiently large $n$, there exists an $n$-vertex graph $G$ with
\begin{equation}\label{equ:main}
\max\{\omega(G),\alpha(G)\}<\exp\bigl((\log n)^{99/100}\bigr) 
\end{equation}
such that $G$ is $H$-free for every graph $H$ that admits a rotation.
\end{theorem}
Since the bound in Theorem~\ref{thm:main} is $n^{o(1)}$,
Conjecture~\ref{conj:eh} fails for each such $H$ and, by taking
complements, for $\overline H$ as well. In particular, the following corollary holds. 

\begin{corollary}\label{cor:examples}
Conjecture~\ref{conj:eh} fails for all cycles of length at least seven and for almost all trees.
\end{corollary}

\begin{proof}
We give the two rotations illustrated in Figure~\ref{fig:rotations}.
Number the vertices of $C_\ell$ clockwise from $v_0$ to $v_{\ell-1}$, where $\ell\ge7$. Place tokens $1,2,3$ at $v_0,v_2,v_4$, respectively.
Move tokens $3,2,1$ in this order, each one step clockwise.
This takes three slides to move tokens $1,2,3$ to $v_1,v_3,v_5$, respectively. 
Similarly, we can take another three slides to move tokens $1,2,3$ to $v_2,v_4,v_6$, respectively. Since $\ell\ge7$, token~$3$ can now continue clockwise to $v_0$. So $C_\ell$ admits a rotation.

For trees it suffices to consider the tree obtained by subdividing
each edge of $K_{1,4}$ once. Place the tokens at three of its four
leaves. Move token~$3$ to the vacant leaf, token~$2$ to the leaf
just vacated by token~$3$, and token~$1$ to the initial position
of token~$2$. Finally move token~$3$ to the initial position of
token~$1$. Each move along a path is legal since the two stationary
tokens lie at the ends of the other two branches. Almost every tree
contains this nine-vertex tree as a subtree (see~\cite{AHK,Law,Schwenk}), which must be induced.
This proves that almost every tree admits a rotation. 
Now this corollary follows from Theorem~\ref{thm:main} directly. 
\end{proof}

\begin{center}
\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}
  \cycleframe{0.83}{0}{2}{4}
  \cycleframe{4.92}{1}{3}{5}
  \cycleframe{9.01}{2}{4}{6}
  \cycleframe{13.10}{2}{4}{0}
  \foreach \i/\seq in {0/{3,2,1},1/{3,2,1},2/3} {
    \draw[moveArrow] (4.09*\i+2.03,0)--node[above,font=\scriptsize] {$\seq$} (4.09*\i+3.72,0);
  }
  \begin{scope}
    \pgftransformyshift{-2.2cm}
    \treeframe{0.75}{1}{2}{3}
    \treeframe{3.86}{1}{2}{4}
    \treeframe{6.97}{1}{3}{4}
    \treeframe{10.08}{2}{3}{4}
    \treeframe{13.19}{2}{3}{1}
    \foreach \i/\j in {0/3,1/2,2/1,3/3} {
      \draw[moveArrow] (3.11*\i+1.67,0)--node[above,font=\scriptsize] {$\j$} (3.11*\i+2.94,0);
    }
  \end{scope}
\end{tikzpicture}
\medskip
\captionof{figure}{The two rotations.
In the top row, the arrows indicate the order of the clockwise slides.
In the bottom row, each indicated token moves to the currently unoccupied leaf.}
\label{fig:rotations}
\end{minipage}
\end{center}

The tree case of Corollary~\ref{cor:examples} also has a consequence
for graph colouring.
Gy\'arf\'as~\cite{Gy} and Sumner~\cite{Sumner} independently conjectured
that, for every tree $T$, the chromatic number $\chi(G)$ of a $T$-free
graph $G$ is bounded by a function of $\omega(G)$.
Scott and Seymour~\cite[Conjecture~1.3]{SS} formulated a stronger
conjecture, asserting that for every tree $T$, 
\[
\mbox{there exists a polynomial $f$ such that $\chi(G)\le f(\omega(G))$ for every $T$-free graph $G$.}
\]
It follows readily from Theorem~\ref{thm:main} that this stronger conjecture fails for every tree $T$ that admits a rotation.
Indeed, fix such a tree $T$. For arbitrarily large $n$,
Theorem~\ref{thm:main} yields a $T$-free graph $G$ on $n$ vertices
satisfying
\(\omega(G)=n^{o(1)}\)
and \(\chi(G)\ge \frac{n}{\alpha(G)}\ge n^{1-o(1)}.
\)
Consequently, for every polynomial $f$, there exist $T$-free graphs $G$ of arbitrarily large order such that $\chi(G)>f(\omega(G))$.

\paragraph{Organization of the paper.}
In Section~\ref{sec:reduction} we give two conditions
(namely,~\ref{cond:three} and~\ref{cond:slide} of
Proposition~\ref{prop:criterion}) on a graph equipped with
suitable auxiliary maps.
Together they ensure that the graph admits no rotation and give an upper bound on its independence
number. In Section~\ref{sec:tuples} we construct a graph $G_0$
satisfying~\ref{cond:slide} and then take an induced subgraph $G_1$ of $G_0$ satisfying both~\ref{cond:three} and~\ref{cond:slide}. 
In Section~\ref{sec:sample} we use
the degree estimate in Proposition~\ref{prop:degree} to bound
the number of large cliques in $G_1$. 
We then take a random induced subgraph $G$ of $G_1$ to obtain the
desired bound on $\omega(G)$. This completes the proof of
Theorem~\ref{thm:main}, assuming Proposition~\ref{prop:degree}.
In Section~\ref{sec:degree}, we prove Proposition~\ref{prop:degree}
by choosing the auxiliary maps in Construction~\ref{con:graph}.

\section{Proof reduction}\label{sec:reduction}
Our goal is to construct arbitrarily large graphs $G$ that satisfy
\eqref{equ:main} and are $H$-free for every graph $H$ that admits
a rotation.
The latter requirement is equivalent to saying that $G$ itself admits
no rotation, since every sequence of slides in an induced subgraph
of $G$ is also valid in $G$.
Our strategy is to construct $G$ so that whenever the three tokens
return to their initial set of vertices, at least one of them returns to its own starting vertex.
The main result of this section, Proposition~\ref{prop:criterion},
gives sufficient conditions for $G$ to have this property.
After proving the proposition, we outline the key ideas behind
the construction of a graph $G$ satisfying these conditions.

Throughout, for a positive integer $k$, we write $[k]=\{1,\ldots,k\}$.
The vertices of $G$ will be tuples $x=(x_1,\ldots,x_d)\in[m]^d$
for some suitable integers $m$ and $d$.
For two vertices $x,y$, let
\[
    S(x,y)=\{j\in[d]:x_j=y_j\}
\]
denote the set of coordinates on which they agree.
Since the construction of $G$ is somewhat involved, we defer its
precise definition to Section~\ref{Sec:constr}.
For now, we emphasise that $V(G)$ and $E(G)$ will be chosen to ensure
the following property:
at any stage, the three occupied vertices can be ordered as $x,y,z$
so that
\[
    S(x,y)=S(x,z)\subseteq S(y,z).
\]
This leaves two possibilities, namely $S(x,z)\subsetneq S(y,z)$
and $S(x,z)=S(y,z)$.
Suppose that, after a sequence of slides, the three tokens again
occupy their initial set of vertices $\{x,y,z\}$.
Our construction of $G$ will guarantee the following.
\begin{itemize}
    \item If the above inclusion is strict, the token initially at $x$
    returns to $x$.
    \item If all three sets coincide, each token returns to its
    own starting vertex.
\end{itemize}
In either case, at least one token returns to its starting vertex,
which rules out a rotation.

Building on the ideas above, we now prove the following criterion,
which not only rules out rotations but also gives an upper bound on
the independence number.
Let $G$ be a graph on $V\subseteq[m]^d$ and let $Q$ be a
nonempty finite set. For each set $S\subseteq [d]$, take a map $f_S:V\to Q^d$.
We write $f_S(x)_j$ for the $j$th entry of $f_S(x)$ and require
that, whenever $x,y$ are distinct and nonadjacent and $S(x,y)=S$,
\begin{equation}\label{eq:separate}
                  f_S(x)_j\ne f_S(y)_j\qquad(j\notin S).
\end{equation}

\begin{proposition}\label{prop:criterion}
Suppose that $G$ is a graph equipped with maps $f_S$ satisfying~\eqref{eq:separate}.
Assume that $G$ satisfies the following two conditions:
\begin{itemize}
\usecounter{condition}
\renewcommand{\labelitemi}{\normalfont\bfseries\thecondition}
\item\label{cond:three}
Every independent set of three vertices can be ordered as $x,y,z$
so that
\[
                   S(x,y)=S(x,z)\subseteq S(y,z).
\]
\item\label{cond:slide}
Let $uu'$ be an edge and let $v$ be nonadjacent to both ends.
Neither of $S(u,v)$ and $S(u',v)$ properly contains the other.
If the two sets are equal, then $f_{S(u,v)}$ takes the same
value at $u$ and $u'$.
\end{itemize}
Then, $G$ admits no rotation.
Moreover, if $|S(x,y)|$ takes at
most $k$ distinct values over all pairs of distinct nonadjacent
vertices, then $\alpha(G)\le |Q|^k$.
\end{proposition}

\begin{proof}
We first show that a slide preserves the inclusion relations
among the three sets of common coordinates. Suppose that one
token slides from $u$ to $u'$ while the other two remain at $v,w$.
Since $T=S(v,w)$ stays fixed, we compare each of the other
two sets with $T$. By~\ref{cond:three}, exactly one of
\[
              S(u,v)\subsetneq T,\qquad S(u,v)=T,\qquad
              S(u,v)\supsetneq T
\]
holds before the slide, and the same three alternatives apply
to $S(u',v)$ after the slide. We claim that the alternative
cannot change. Indeed, if it did, then, reversing the slide if
necessary, we would have
\[
                    S(u,v)\subseteq T\subseteq S(u',v)
\]
with at least one inclusion strict. This would give
$S(u,v)\subsetneq S(u',v)$, contrary to~\ref{cond:slide}, since
$uu'$ is an edge and $v$ is adjacent to neither end. Interchanging
$v$ and $w$ shows that the relation between $S(u,w)$ and $T$
is also preserved.

Now name the initial positions $x,y,z$ as in~\ref{cond:three}
and follow the tokens that start at these vertices. Suppose first that
\begin{equation}\label{eq:strict}
                    S(x,y)=S(x,z)\subsetneq S(y,z).
\end{equation}
Write $x',y',z'$ for the respective positions of these tokens
after one slide. We show that
\[
                    S(x',y')=S(x',z')\subsetneq S(y',z').
\]
If the token at $x$ moves, both $S(x',y)$ and $S(x',z)$ remain
proper subsets of the fixed set $S(y,z)$ by the claim. They are
therefore equal by~\ref{cond:three}. If the token at $y$ moves,
comparison with $S(x,z)$ gives $S(x,y')=S(x,z)$ and
$S(y',z)\supsetneq S(x,z)$. The case of $z$ is symmetric.
It follows by induction that the tokens initially at $y,z$
always occupy the two positions that
agree in the most coordinates. When the occupied vertices are
again $x,y,z$, only the pair $\{y,z\}$ attains this maximum
by~\eqref{eq:strict}. The token that started at $x$ must therefore
be back at $x$.

Suppose instead that $S(x,y)=S(x,z)=S(y,z)=S$. In a slide from
$u$ to $u'$ with $v,w$ fixed, the claim gives
$S(u',v)=S(u',w)=S(v,w)=S$. Thus all three sets remain equal to
the original $S$ throughout the sequence. By~\ref{cond:slide},
$f_S(u')=f_S(u)$ at every slide. Since $x\ne y$, we may fix a
coordinate $j\notin S$. By~\eqref{eq:separate}, the three entries
$f_S(x)_j,f_S(y)_j,f_S(z)_j$ are pairwise distinct. Hence no token
can reach the starting vertex of another. This rules out a
rotation in the second case as well.

We next bound $\alpha(G)$. We shall partition an independent set
into at most $|Q|$ classes so that the minimum of $|S(u,v)|$ over
distinct vertices increases in each nonsingleton class. Let $U$ be
an independent set with $|U|\ge2$. Choose distinct $x,y\in U$
minimising $|S(x,y)|$ and put $S=S(x,y)$. For any
$z\in U\setminus\{x,y\}$, condition~\ref{cond:three} gives either
$S\subseteq S(x,z)$ or $S(x,z)\subsetneq S$. Minimality rules
out the latter, so every vertex of $U$ agrees with $x$ on $S$.
In particular, $S\subseteq S(u,v)$ for all $u,v\in U$.

Fix $j\notin S$ and group the vertices $u\in U$ according to
$f_S(u)_j\in Q$. If distinct $u,v$ lie in the same class, then
$f_S(u)_j=f_S(v)_j$. By~\eqref{eq:separate}, this rules out
$S(u,v)=S$, and hence $S\subsetneq S(u,v)$. Repeating the
partition in every nonsingleton class gives strictly increasing
minima along any sequence of nested classes. Since $|S(u,v)|$
takes at most $k$ values, all classes are singletons after at most
$k$ rounds. Each round gives at most $|Q|$ parts per class,
so $|U|\le |Q|^k$, proving Proposition~\ref{prop:criterion}.
\end{proof}

\medskip

In the remainder of this section, we briefly explain how we derive
the two conditions in Proposition~\ref{prop:criterion}.
We take $Q$ to be a finite set
of integer vectors of some large dimension and let $f_S(x)_j$
depend only on $x_j$ for fixed $S,j$. For distinct nonadjacent
vertices $u,v$ with $S(u,v)=S$, we strengthen~\eqref{eq:separate}
by requiring
\[
 f_S(v)_j-f_S(u)_j=w\ne0\quad(j\notin S),
 \qquad f_R(u)=f_R(v)\quad(R\subsetneq S).
\]
Here $w$ is independent of $j$, and the second equality is
required whenever $f_R$ is defined.

For~\ref{cond:three}, the configuration to exclude is a triple of
occupied vertices $x,y,z$ with $x_j=y_j\ne z_j$ and
$x_\ell=z_\ell\ne y_\ell$ for some $j,\ell$. Put $S=S(y,z)$.
If the $j$th and $\ell$th entries of $f_S(y)$ are $a,b$, the
common difference $w$ for $(y,z)$ gives
\[
\renewcommand{\arraystretch}{1.15}
\begin{array}{c|cc|c}
       & \text{$j$th entry} & \text{$\ell$th entry}
       & \text{sum} \\ \hline
 f_S(y) & a   & b   & a+b    \\
 f_S(x) & a   & b+w & a+b+w  \\
 f_S(z) & a+w & b+w & a+b+2w
\end{array}
\]
Thus a violation of~\ref{cond:three} would yield a nontrivial
three-term arithmetic progression in the last column, which
we can avoid by restricting these relevant vectors to a common sphere.
The condition~\ref{cond:slide} will follow directly from our definition of adjacency. 

\section{The construction and the proof of Theorem~\ref{thm:main}}\label{Sec:constr}

\subsection{The auxiliary graphs \texorpdfstring{$G_0$ and $G_1$}{G0 and G1}}\label{sec:tuples}

We first define a graph $G_0$ on $[m]^d$ satisfying~\eqref{eq:separate}
and condition~\ref{cond:slide} of Proposition~\ref{prop:criterion}.
We then use the spheres described in Section~\ref{sec:reduction}
to obtain an induced subgraph $G_1$ that also satisfies~\ref{cond:three}.
We choose $a$ in the proof of
Theorem~\ref{thm:main}, and Proposition~\ref{prop:degree} specifies
$d$ and $m$ in terms of $a$. In the following construction,
it suffices to assume that $f_S(x)_j$ depends only on $x_j$ for
fixed $S,j$. For the degree estimate in Proposition~\ref{prop:degree},
we shall specify $Q$ in Section~\ref{sec:maps} and choose the
maps $f_S$ in Section~\ref{sec:block}.

\par\medskip
\begingroup
\setlength{\fboxrule}{0.45pt}
\setlength{\fboxsep}{9pt}
\noindent\hspace*{0.5em}\fbox{%
\begin{minipage}{\dimexpr\linewidth-1em-2\fboxsep-2\fboxrule\relax}
\begin{construction}\label{con:graph}
Let $a,d,m$ be positive integers with $d>3a+9$, and let $Q$ be
a nonempty finite set of integer vectors of the same dimension.
For each $S\subseteq[d]$ with $9\le |S|\le3a+9$, let
$f_S:[m]^d\to Q^d$ be a map (to be chosen in the proof of
Lemma~\ref{lem:block}) such that, for all $x,y\in[m]^d$,
\[
    x_j=y_j\quad\Longrightarrow\quad f_S(x)_j=f_S(y)_j
    \qquad (j\in[d]).
\]

\smallskip\noindent
\textbf{Step 1. The graph $G_0$ on $[m]^d$.}
Two distinct vertices $x,y\in[m]^d$ are nonadjacent in $G_0$
if and only if all three of the following conditions hold.
\begin{itemize}
\usecounter{adjacency}
\renewcommand{\labelitemi}{\normalfont\bfseries\theadjacency}

\item\label{cond:range}
$9\le |S(x,y)|\le3a+9$.

\item\label{cond:proper}
For every $R\subsetneq S(x,y)$ with $|R|\ge9$,
we have $f_R(x)=f_R(y)$.

\item\label{cond:difference}
With $S=S(x,y)$, there exists a nonzero vector $w$ such that
\begin{equation}\label{eq:diff}
    f_S(y)_j-f_S(x)_j=w
    \qquad (j\notin S).
\end{equation}
\end{itemize}

\smallskip\noindent
\textbf{Step 2. The induced subgraph $G_1$.}
Place two vertices of $[m]^d$ in the same class if and only if,
for every $S\subseteq[d]$ with $9\le |S|\le 3a+9$ and every
$1\le j<\ell\le d$, the quantity
\begin{equation}\label{eq:sphere}
    \bigl\|f_S(x)_j+f_S(x)_\ell\bigr\|^2
\end{equation}
has the same value at both vertices. Let $V$ be a largest class
and set $G_1=G_0[V]$.
\end{construction}
\end{minipage}%
}\par
\endgroup
\medskip

The next lemma holds for every choice of the parameters $a,m,d$ and the functions $f_S$ in Construction~\ref{con:graph}.

\begin{lemma}\label{lem:construction}
The graph $G_1$ admits no rotation and satisfies
$\alpha(G_1)\le |Q|^{3a+1}$.
\end{lemma}

\begin{proof}
We first verify~\eqref{eq:separate} and~\ref{cond:slide} in
$G_0$. The former follows from~\eqref{eq:diff} since $w\ne0$.
For~\ref{cond:slide}, let $uu'$ be an edge of $G_0$ and let $v$
be nonadjacent to both ends. By symmetry it suffices to consider
$S(u,v)\subseteq S(u',v)$. Put $S=S(u,v)$. We shall show that
$S(u',v)=S$ and $f_S(u')=f_S(u)$.

Both $u$ and $u'$ agree with $v$ on $S$, so $S\subseteq S(u,u')$.
Every proper subset of $S$ is a proper subset of both $S(u,v)$
and $S(u',v)$. Applying Step~1 to the pairs $u,v$ and $u',v$ gives
\begin{equation}\label{eq:smaller}
              f_R(u)=f_R(v)=f_R(u')\qquad
              (R\subsetneq S,\ |R|\ge9).
\end{equation}

We next compare $f_S(u)$ and $f_S(u')$. Let $w\ne0$ be the
vector in~\eqref{eq:diff} for $(u,v)$. For $(u',v)$ there are
two possibilities.
\begin{itemize}
\item If $S(u',v)=S$, equation~\eqref{eq:diff} gives a nonzero
vector $w'$ with $f_S(v)_j-f_S(u')_j=w'$ for every $j\notin S$.
\item If $S\subsetneq S(u',v)$, then $f_S(u')=f_S(v)$ by Step~1
applied to $u',v$. In this case put $w'=0$.
\end{itemize}
\noindent
In either case, subtraction gives
\[
               f_S(u')_j-f_S(u)_j=w-w'\qquad(j\notin S).
\]
We claim that $w'=w$. Otherwise $u$ and $u'$ differ at every
coordinate outside $S$, since equal entries would have equal
images. Thus $S(u,u')=S$. Together with~\eqref{eq:smaller}, the
common nonzero difference $w-w'$ would make $u$ and $u'$
nonadjacent in $G_0$, a contradiction. In particular, $w'\ne0$,
so $S(u',v)=S$. The entries of $f_S(u')$ and $f_S(u)$ agree
outside $S$ by subtraction and on $S$ because $u'_j=u_j$
there. This proves~\ref{cond:slide}.

Since $G_1$ is an induced subgraph of $G_0$, both~\eqref{eq:separate}
and~\ref{cond:slide} hold in $G_1$. It remains to prove~\ref{cond:three}.
Take three pairwise nonadjacent vertices of $G_1$. We claim that
at all coordinates where exactly two of the three vertices agree,
the agreeing pair is the same. Otherwise we can name the vertices
$x,y,z$ so that for some $j<\ell$ we have
\[
                 x_j=y_j\ne z_j,\qquad x_\ell=z_\ell\ne y_\ell.
\]
Put $S=S(y,z)$, so $j,\ell\notin S$, and let $w\ne0$ be the
vector in~\eqref{eq:diff} for $(y,z)$. Since $f_S(x)_j=f_S(y)_j$
and $f_S(x)_\ell=f_S(z)_\ell$, the three sums
\[
   f_S(y)_j+f_S(y)_\ell,\qquad
   f_S(x)_j+f_S(x)_\ell,\qquad
   f_S(z)_j+f_S(z)_\ell
\]
form an arithmetic progression with common difference $w$.
Only the $\ell$-th entry changes from the first sum to the
second, and only the $j$th entry changes from the second to
the third. By Step~2 all three sums have the same Euclidean
norm. This is impossible since the midpoint of two distinct
points on a sphere lies strictly inside it.

If exactly two vertices agree at some coordinate, name them
$y,z$ and the remaining vertex $x$. Then $S(x,y)$ and $S(x,z)$
both consist of the coordinates on which all three agree,
so $S(x,y)=S(x,z)\subseteq S(y,z)$. If there is no such
coordinate, the three sets coincide in any ordering.
This proves~\ref{cond:three}. By Step~1 the only possible sizes
of $S(x,y)$ for distinct nonadjacent $x,y$ are $9,\ldots,3a+9$.
Applying Proposition~\ref{prop:criterion} to $G_1$ with $k=3a+1$
gives both conclusions.
\end{proof}

\subsection{Choosing the final induced subgraph}\label{sec:sample}
Every induced subgraph of $G_1$ inherits the conclusions of
Lemma~\ref{lem:construction}. We still need to make $|Q|^{3a+1}$
small and $|V|$ large enough to choose the final vertex set.
The next proposition gives both bounds and a degree estimate
that will allow us to restrict large cliques in $G_1$.

\begin{proposition}\label{prop:degree}
Let $a$ be a sufficiently large integer and take $d=200a^8$ and
$m=2^{40a^{92}}$ in Construction~\ref{con:graph}. One can choose
$Q$ and the maps $f_S$ so that $|Q|^{3a+1}<m$ and the following
hold for every graph $G_1=G_0[V]$ obtained in Step~2.
\begin{itemize}
\item $|V|\ge m^{d-1}$.
\item Every $W\subseteq V$ with $|W|\ge m^{d-2a}$ contains a vertex
that is nonadjacent in $G_1$ to at least $m^{-11}|W|$
vertices of $W$.
\end{itemize}
\end{proposition}

We prove Proposition~\ref{prop:degree} in Section~\ref{sec:degree}.
We shall also use the graph container method of Kleitman and
Winston~\cite{KW}. The following bound is obtained by applying
the result of Buci\'c, Fox and Pham~\cite[Lemma~12]{BFP}
to the complement.

\begin{lemma}\label{lem:count}
Let $F$ be a graph, let $u$ be a positive integer and let
$0<\varepsilon\le1$. Suppose that for every $W\subseteq V(F)$
with $|W|\ge u$, the induced subgraph $F[W]$ has minimum
degree at most $(1-\varepsilon)|W|$.
Then, for any integers $0\le h\le k$ satisfying
$(1-\varepsilon)^h|V(F)|\le u,$
the number of cliques of size $k$ in $F$ is at most
\[
              \binom{|V(F)|}{h}\binom{u}{k-h}.
\]
\end{lemma}

\medskip

Assuming Proposition~\ref{prop:degree}, we prove
Theorem~\ref{thm:main} by showing that a random induced subgraph $G$ of $G_1$ of the required order can avoid all large cliques.

\begingroup
\renewcommand{\proofname}{Proof of Theorem~\ref{thm:main}, assuming Proposition~\ref{prop:degree}.}
\begin{proof}
Let $n$ be a sufficiently large integer, and let $a$ be the least
positive integer such that $2^{40a^{93}}\ge n$. Fix
$d,m,Q$ and the maps given by Proposition~\ref{prop:degree}.
Take any $G_1=G_0[V]$ from Step~2. Since $n\le m^a\le m^{d-1}\le |V|$,
we can choose $n$ vertices of $G_1$.

Put $h=m^{12}$. By Proposition~\ref{prop:degree}, every
$W\subseteq V$ with $|W|\ge m^{d-2a}$ satisfies
\[
          \delta(G_1[W])\le (1-m^{-11})|W|-1.
\]
Moreover, we have $(1-m^{-11})^h|V|
       \le \mathrm e^{-m}m^d
       \le m^{d-2a}.$
Applying Lemma~\ref{lem:count} with $\varepsilon=m^{-11}$,
$u=m^{d-2a}$ and $k=3h$, we conclude that the number of
cliques of size $3h$ in $G_1$ is at most
\begin{equation}\label{eq:cliques}
          \binom{|V|}{h}\binom{m^{d-2a}}{2h}.
\end{equation}

We now choose an $n$-element subset $X$ of $V$ uniformly at
random, keeping $G_1$ fixed. Each clique of size $3h$ lies in $X$ with
probability at most $(n/|V|)^{3h}$. By~\eqref{eq:cliques},
the expected number of such cliques in $G_1[X]$ is at most
\[
 \binom{|V|}{h}\binom{m^{d-2a}}{2h}\left(\frac{n}{|V|}\right)^{3h}
   \le \left(\frac{m^{2(d-2a)}n^3}{|V|^2}\right)^h
   \le m^{(2-a)h}<1,
\]
where we used $n\le m^a$ and $|V|\ge m^{d-1}$. We may therefore
choose a set $X$ of $n$ vertices containing no clique of size $3h$ and put
\[
                         G=G_1[X]=G_0[X].
\]
Then $|V(G)|=n$ and $\omega(G)<3m^{12}$. By
Lemma~\ref{lem:construction} and the choice of $Q$,
$\alpha(G)\le\alpha(G_1)\le |Q|^{3a+1}<m$. Every induced
subgraph of $G$ is also an induced subgraph of $G_1$, so any
sequence of slides in it is legal in $G_1$. Since $G_1$ admits
no rotation, $G$ is $H$-free for every $H$ that admits a rotation.

Finally, the minimality of $a$ gives $2^{40(a-1)^{93}}<n$.
Taking natural logarithms, we obtain
\[
 \log(3m^{12})=O(a^{92})=O\bigl((\log n)^{92/93}\bigr)
                  <(\log n)^{99/100}
\]
for sufficiently large $n$. This proves~\eqref{equ:main}.
\end{proof}
\endgroup

\section{The proof of Proposition~\ref{prop:degree}}\label{sec:degree}

We now prove Proposition~\ref{prop:degree}. In Section~\ref{sec:maps}, we choose $Q$ and verify the first
requirement of Proposition~\ref{prop:degree}.
In Section~\ref{sec:block}, we complete the proof of
Proposition~\ref{prop:degree} by assuming for a contradiction that the second requirement in Proposition~\ref{prop:degree} fails.

Throughout this section, $a$ is taken to be a sufficiently large integer, $d=200a^8$ and $m=2^{40a^{92}}$.

\subsection{A lower bound on the order of \texorpdfstring{$G_1$}{G1}}\label{sec:maps}

For each $S\subseteq[d]$ with $9\le |S|\le3a+9$, let $K(S)$ be
a nine-element subset of $S$. We require that
\begin{equation}\label{eq:reuse}
  |S|=|S'|\ \text{ and }\ K(S)=K(S')
  \quad\Longrightarrow\quad f_S=f_{S'}.
\end{equation}
We shall specify the sets $K(S)$ in the proof of
Lemma~\ref{lem:block}. The following properties
hold for any choice of the sets $K(S)$, provided that the maps $f_S$ satisfy~\eqref{eq:reuse}.

\begin{lemma}\label{lem:counts}
In Construction~\ref{con:graph}, take $Q=[d^5]^{d^9}$ and write
$q=|Q|$. Then $q^{3a+1}<m$ and, under~\eqref{eq:reuse}, the
following hold.
\begin{itemize}
\item Every largest class $V$ in Step~2 of Construction~\ref{con:graph} has size at least $m^{d-1}$.
\item For each $S\subseteq[d]$ with $9\le |S|\le3a+9$, the tuple
\begin{equation}\label{eq:data}
       \bigl(f_R(x)\bigr)_{R\subseteq S,\ |R|\ge9}
\end{equation}
takes fewer than $B/q$ values as $x$ ranges over $[m]^d$, where
$B=m^{1/(40a)}$.
\end{itemize}
\end{lemma}

\begin{proof}
Since $\log q=5d^9\log d=O(a^{72}\log a)$ and
$\log m=40a^{92}\log 2$, we have $q^{3a+1}<m$.

By~\eqref{eq:reuse} there are at most $(3a+1)\binom d9$ distinct
maps. Each contributes $\binom d2$ squared norms to Step~2.
Every sum in~\eqref{eq:sphere} has $d^9$ components, each at most
$2d^5$, so its squared norm is an integer between $0$ and $4d^{19}$.
Thus the number of classes is at most
\[
 (4d^{19}+1)^{(3a+1)\binom d9\binom d2}
     =\exp\bigl(O(ad^{11}\log d)\bigr)<m,
\]
since $ad^{11}=O(a^{89})$. The classes partition $[m]^d$, giving
$|V|\ge m^{d-1}$.

For fixed $S$, it suffices to specify one image in $Q^d$ for
each distinct pair $(|R|,K(R))$ in~\eqref{eq:data}. Since
$K(R)\subseteq R\subseteq S$, there are at most
$(3a+1)\binom{3a+9}{9}=O(a^{10})$ such pairs. Hence the number
of possible tuples is at most
\begin{equation}\label{eq:count}
        q^{O(a^{10}d)}
        =\exp\bigl(O(a^{90}\log a)\bigr)<B/q,
\end{equation}
where we used $\log B=a^{91}\log 2$.
\end{proof}

We retain $Q,q,B$ from Lemma~\ref{lem:counts} and
assume~\eqref{eq:reuse} throughout the rest of the section.

\subsection{The degree estimate for $G_1$}\label{sec:block}

Suppose that $W\subseteq V$ violates the degree estimate in
Proposition~\ref{prop:degree}. The following proposition gives
a large subset $W_0\subseteq W$ whose vertices agree on a set
$I\subseteq[d]$ of coordinates. We call a coordinate $j\in[d]$
\emph{free} if $j\notin I$. The main conclusion is that $W_0$
contains a large subset $W_1$ in which any two vertices agreeing
in exactly nine free coordinates are adjacent.

\begin{proposition}\label{prop:common}
Let $W\subseteq V$ have size at least $m^{d-2a}$ and suppose
that each vertex of $W$ is nonadjacent in $G_1$ to fewer than
$m^{-11}|W|$ other vertices of $W$. There exist $I\subseteq[d]$
with $|I|\le3a$ and sets $W_1\subseteq W_0\subseteq W$ with
$|W_0|\ge m^{-1/2}|W|$ and $|W_1|\ge 3|W_0|/4$ such that
\begin{itemize}
\usecounter{conclusion}
\renewcommand{\labelitemi}{\normalfont\bfseries\theconclusion}
\item\label{cond:fixed} All vertices of $W_0$ agree on $I$.
\item\label{cond:frequency} For each $j\notin I$ and $u\in[m]$,
at most $B^{-4}|W_0|$ vertices $x\in W_0$ satisfy $x_j=u$.
\item\label{cond:adjacency} If $x,y\in W_1$ agree in exactly nine
coordinates outside $I$, then $xy\in E(G_1)$.
\end{itemize}
\end{proposition}

\begin{proof}
Start with $W_0=W$ and $I=\varnothing$. Whenever a value occurs
at a coordinate outside $I$ on more than a fraction $B^{-4}$ of
$W_0$, retain only the vertices with that value there and add the
coordinate to $I$. At termination~\ref{cond:fixed}
and~\ref{cond:frequency} hold. Since each step retains at least
a fraction $B^{-4}=m^{-1/(10a)}$ of the vertices,
\[
       m^{d-|I|}\ge |W_0|\ge m^{-|I|/(10a)}|W|
                       \ge m^{d-2a-|I|/(10a)} .
\]
Thus $|I|(1-1/(10a))\le2a$, so $|I|\le3a$ and
$|W_0|\ge m^{-1/2}|W|$.

For each nine-element set $J$ of free coordinates, let $S=I\cup J$.
Then $9\le|S|\le3a+9$. Partition $W_0$ according to
\[
              (x_j)_{j\in J}
       \qquad\text{and}\qquad
              \bigl(f_R(x)\bigr)_{R\subseteq S,\ |R|\ge9}.
\]
Choose one representative from each class. By Lemma~\ref{lem:counts}
we need at most $m^9B$ representatives for each $J$, and at most
$d^9m^9B$ in total. Let $W_1$ be their common neighbourhood in
$G_1[W_0]$. Each representative excludes at most
$1+m^{-11}|W|\le 2m^{-11}|W|$ vertices, including itself. Hence
\[
       |W_0\setminus W_1|
         \le 2d^9m^9B\cdot m^{-11}|W|
         \le 2d^9Bm^{-3/2}|W_0|\le \tfrac14|W_0|.
\]

To prove~\ref{cond:adjacency}, suppose that $x,y\in W_1$ are
nonadjacent and agree in exactly nine free coordinates. Let $J$
be the set of these coordinates, so $S(x,y)=I\cup J=S$. We
show that the representative $r$ of the class of $x$ for this $J$
is also nonadjacent to $y$.

The vertices $r,y$ agree on $S$. Since $f_S(r)=f_S(x)$,
\eqref{eq:diff} gives
\[
        f_S(y)_j-f_S(r)_j=f_S(y)_j-f_S(x)_j=w\ne0
        \qquad(j\notin S).
\]
It follows that $r_j\ne y_j$ for all $j\notin S$, so $S(r,y)=S$.
Also $f_R(r)=f_R(x)=f_R(y)$ for every $R\subsetneq S$ with
$|R|\ge9$. Thus $r,y$ are nonadjacent by Step~1 of
Construction~\ref{con:graph}, contrary to $y\in W_1$.
\end{proof}

Fix a set $J$ of nine free coordinates and put $S=I\cup J$.
Our next goal is to use
Proposition~\ref{prop:common}\ref{cond:adjacency}
to restrict the possible values of a single entry of $f_S(x)$
for $x\in W_1$. We shall need the following lemma.

\begin{lemma}\label{lem:image}
Let $\varnothing\ne D\subseteq[d]$ and let $E$ be a set of tuples
$u=(u_j)_{j\in D}$ with $u_j\in Q$. Suppose that for distinct $u,v\in E$ the differences $v_j-u_j$,
$j\in D$, are not all equal. One can assign to each $u\in E$ a
coordinate in $D$ so that, among tuples assigned $j$, fixing all
other entries leaves at most $q^{1-1/(2d)}$ choices for $u_j$.
\end{lemma}

\begin{proof}
Recall that each entry of $u\in E$ is a vector in $[d^5]^{d^9}$.
Subtract from every entry of $u$ the vector of componentwise
minima over $j\in D$. The resulting tuple determines $u$, since
two tuples with the same result would differ by a common vector.
In each component at least one entry is now zero. There are at
most $|D|$ choices for its position and at most $d^5$ choices for
each remaining integer. Thus
\begin{equation}\label{eq:image-size}
      |E|\le \bigl(|D|(d^5)^{|D|-1}\bigr)^{d^9}
        \le q^{|D|-4/5}<\bigl(q^{1-1/(2d)}\bigr)^{|D|},
\end{equation}
where we used $|D|\le d$ and $q=(d^5)^{d^9}$.

If $E$ is nonempty, we claim that for some $j\in D$ we can fix
all other entries and leave between one and $q^{1-1/(2d)}$ tuples.
Otherwise, order the coordinates of $D$ increasingly. Every
initial segment of length less than $|D|$ occurring in $E$
would have more than $q^{1-1/(2d)}$ extensions by one entry.
Indeed, take a tuple beginning with that segment and vary only
the next entry. Multiplying over all $|D|$ steps
contradicts~\eqref{eq:image-size}.

Fix the other entries as in the claim, assign $j$ to all tuples
with these entries and remove them from $E$. Repeat until $E$ is empty.
The claim applies to every nonempty subset of $E$, and all
tuples assigned $j$ with the same other entries are removed in
a single step.
\end{proof}

We are now ready to choose the sets $K(S)$ and the maps $f_S$.
Let $I,A\subseteq[d]$ be disjoint with $|I|\le3a$ and
$|A|=a^6$. We consider sets $U\subseteq[m]^d$ whose
vertices agree on $I$ and satisfy
\[
   x,y\in U,\quad S(x,y)=I\cup J
   \quad\Longrightarrow\quad xy\in E(G_0)
\]
for every nine-element subset $J$ of $A$.

\begin{lemma}\label{lem:block}
The sets $K(S)$ and maps $f_S$ can be chosen subject to~\eqref{eq:reuse}
so that for every such $I,A,U$ one can assign to each vertex of
$U$ a coordinate outside $I$ with the following property.
Among vertices assigned $j$, fixing the coordinates on
$A\setminus\{j\}$ leaves fewer than $B$ choices for $x_j$.
\end{lemma}

\begin{proof}
For each $S$ with $9\le |S|\le3a+9$, choose $K(S)$ uniformly
from its nine-element subsets, independently for different $S$.
For fixed $I,A$, consider
\[
  \mathcal F=\{I\cup J:J\subseteq A,\ |J|=9,\ K(I\cup J)=J\}.
\]
The sets in $\mathcal F$ correspond to distinct pairs $(|I|+9,J)$
in~\eqref{eq:reuse}, so their maps can be chosen independently.
The events $I\cup J\in\mathcal F$ are independent as $J$ varies,
and
\[
   \mathbb E|\mathcal F|
      =\frac{\binom{a^6}{9}}{\binom{|I|+9}{9}}
      \ge\frac{\binom{a^6}{9}}{\binom{3a+9}{9}}
      =\Theta(a^{45}).
\]
For a sum $X$ of independent Bernoulli variables with mean $\mu$,
the Chernoff bound gives $\Pr(X<\mu/2)\le \exp(-\mu/8)$.
Thus $|\mathcal F|$ falls below half its mean with probability
at most $\exp(-\Omega(a^{45}))$. Since there are at most $3^d$
disjoint pairs $I,A$ and $d=200a^8$, we may fix the sets $K(S)$
so that $|\mathcal F|=\Omega(a^{45})$ for every such pair.

We next describe how to assign a coordinate to each vertex of $U$.
For now take any maps satisfying~\eqref{eq:reuse} and fix $I,A,U$
as above. For each $S=I\cup J$ in $\mathcal F$, group the
vertices of $U$ by their entries on $J$ and their images under
$f_R$ for $R\subsetneq S$ with $|R|\ge9$. Suppose that two vertices $x,y$ in the same class
satisfy~\eqref{eq:diff} for some nonzero vector $w$.
Then $x_i\ne y_i$ for every $i\notin S$, so $S(x,y)=S$.
Hence $xy\in E(G_0)$ by the assumption on $U$.
On the other hand, since $f_R(x)=f_R(y)$ for every
$R\subsetneq S$ with $|R|\ge9$, Construction~\ref{con:graph}
gives $xy\notin E(G_0)$, a contradiction.
We may therefore apply Lemma~\ref{lem:image} to the tuples
$(f_S(x)_i)_{i\notin S}$ in each class and assign to each
vertex the coordinate assigned to its tuple.

For each $x\in U$, choose a coordinate $j$ assigned to $x$ most
often as $S$ ranges over $\mathcal F$, breaking ties by taking
the least such $j$. At least $|\mathcal F|/d$ sets $S$ assign
$j$ to $x$, and each avoids $j$. In particular $j\notin I$.

Fix $j\notin I$ and the entries on $A\setminus\{j\}$. For a set
$S=I\cup J$ in $\mathcal F$ avoiding $j$, the entries on $J$
are now fixed. Delete just the $j$th entry of $f_S(x)$ from
the tuple~\eqref{eq:data}. The remaining entries determine
both the class of $x$ and all the other entries of
$(f_S(x)_i)_{i\notin S}$. For each remaining tuple, collect the
values of $f_S(x)_j$ over all vertices with that tuple to which
$S$ assigns $j$. By Lemma~\ref{lem:image}, this subset of $Q$
has size at most $q^{1-1/(2d)}$.

We now show that a single choice of the maps makes this assignment
work for every $I,A,U$. Choose one random map for each pair
$(|S|,K(S))$, shared by all sets giving this pair. For each
coordinate $i$ and input
$u\in[m]$, choose uniformly in $Q$ the value of $f_S(x)_i$ for
$x_i=u$. Make all choices independent across pairs, coordinates
and inputs.

Fix $I,A,j$ and expose all choices except those for coordinate
$j$ of the maps indexed by $S\in\mathcal F$ with $j\notin S$.
For each such $S$ and fixed vertex $x$, only $f_S(x)_j$ in
\eqref{eq:data} remains unexposed. Indeed, every proper subset
$R$ uses a pair with smaller first component $|R|$.

If the assignment fails for some $U$ at $j$, there are $B$ vertices
assigned $j$ that agree on $A\setminus\{j\}$ and have distinct
values of $x_j$. Each received $j$ from at least $|\mathcal F|/d$
sets $S$. The subsets of $Q$ constraining $f_S(x)_j$ may depend
on $U$ and on the maps. We therefore take a union bound over the
following choices.
\begin{itemize}
\item The $B$ vertices can be chosen in at most $m^{dB}$ ways.
\item For each vertex, the sets assigning it $j$ form a subfamily
of $\mathcal F$. Since $|\mathcal F|\le d^9$, there are at most
$2^{Bd^9}$ choices for the $B$ subfamilies.
\item For each $S\in\mathcal F$ avoiding $j$, deleting one entry
from~\eqref{eq:data} leaves fewer than $B/q$ possible tuples
by~\eqref{eq:count}. For each tuple we choose a subset of $Q$
of size at most $q^{1-1/(2d)}$. There are at most
$(2^q)^{(B/q)d^9}=2^{Bd^9}$ choices in total.
\end{itemize}

Fix these choices. For each vertex and each of its selected sets
$S$, the exposed entries determine which subset must contain
$f_S(x)_j$. We test only these membership conditions, without
conditioning on the assignments. The tested values are independent
and uniform in $Q$, since different sets in $\mathcal F$ use
independent maps and the $B$ inputs $x_j$ are distinct. Each test
succeeds with probability at most $q^{-1/(2d)}$.

Since there are at least $B|\mathcal F|/d$ tests, the probability
that all of them succeed is at most $q^{-B|\mathcal F|/(2d^2)}$. Summing over the choices
of the vertices, the subfamilies and the subsets of $Q$, we find
that for fixed $I,A,j$ the probability of failure for some $U$
is at most
\begin{equation}\label{eq:prob}
 m^{dB}\cdot 2^{Bd^9}\cdot 2^{Bd^9}\cdot q^{-B|\mathcal F|/(2d^2)}.
\end{equation}
The logarithm of the product of the first three factors
in~\eqref{eq:prob} is $O(Ba^{100})$, whereas
\[
       \frac{B|\mathcal F|}{2d^2}\log q
          =\Omega(Ba^{101}\log a)
\]
by $|\mathcal F|=\Omega(a^{45})$ and $\log q=5d^9\log d$.
The failure probability remains below one after summing over
the at most $d3^d$ choices of $I,A,j$. Hence a single choice
of the maps works for all $I,A,U$.
\end{proof}

We now return to $W_1$. By applying Lemma~\ref{lem:block} to
disjoint sets of free coordinates and counting the vertices in
two orders, we shall contradict the lower bound on $|W_1|$
from Proposition~\ref{prop:common}.

\begingroup
\renewcommand{\proofname}{Proof of Proposition~\ref{prop:degree}}
\begin{proof}
Fix the maps from Lemma~\ref{lem:block} and let $G_1=G_0[V]$
for any largest class $V$ in Step~2 of Construction~\ref{con:graph}.
Lemma~\ref{lem:counts} gives $|Q|^{3a+1}<m$ and $|V|\ge m^{d-1}$.
For any set $W$ violating the degree estimate, let $I,W_0,W_1$
be as in Proposition~\ref{prop:common}.

Choose $t=100a^2$ disjoint sets $A_1,\ldots,A_t$ of $a^6$ free
coordinates each. This is possible since $ta^6=d/2$ and $|I|\le3a$.
By Proposition~\ref{prop:common}\ref{cond:fixed}
and~\ref{cond:adjacency}, the vertices of $W_1$ agree on $I$, and
any two agreeing in exactly nine free coordinates are adjacent
in $G_1$ and hence in $G_0$. Apply Lemma~\ref{lem:block} to
$U=W_1$ for each $A_i$.

We first bound the number of choices for the entries on a single
set $A_i$. Fix $i$ and consider the vertices assigned $j$ for $A_i$.
If $j\in A_i$, specify the entries on $A_i\setminus\{j\}$ first.
There are fewer than $B$ choices for $x_j$, so the number of
choices on $A_i$ is at most
\[
               m^{|A_i|-1}B\le m^{|A_i|}/B^2,
\]
since $B^3\le m$.

If $j\notin A_i$, Lemma~\ref{lem:block} bounds the number of
choices for $x_j$ given the entries on $A_i$. We need the
reverse bound. Among these vertices there are fewer than
$Bm^{|A_i|}$ distinct pairs
\[
                   \bigl((x_\ell)_{\ell\in A_i},x_j\bigr).
\]
Call a value of $x_j$ \emph{exceptional} for $i,j$ if it occurs
in more than $m^{|A_i|}/B^2$ such pairs. There are fewer than
$B^3$ exceptional values. For every other value of $x_j$ we
have the desired bound of $m^{|A_i|}/B^2$ choices on $A_i$.

For each $i$ and $j\notin I\cup A_i$, discard from $W_1$ all
vertices with an exceptional value at $j$. By
Proposition~\ref{prop:common}\ref{cond:frequency}, at most
\[
              td\cdot B^3\cdot B^{-4}|W_0|\le |W_0|/4
\]
vertices are discarded. Since $|W_1|\ge3|W_0|/4$, at least
$|W_0|/2$ vertices remain.

Group the remaining vertices by their list $j_1,\ldots,j_t$
of assigned coordinates, one for each $A_i$. Fix one of the
at most $d^t$ classes. Specify the coordinates outside
$\bigcup_i A_i$ first and consider the two orders
\[
        A_1,A_2,\ldots,A_t \qquad\text{and}\qquad
        A_t,A_{t-1},\ldots,A_1 .
\]
If $j_i\in A_i$ or $j_i\notin\bigcup_k A_k$, the bound
$m^{|A_i|}/B^2$ applies in both orders. If $j_i\in A_k$ for
$k\ne i$, it applies in the order in which $A_k$ precedes
$A_i$, since $x_{j_i}$ is then known and is not exceptional.

Choose the order in which the bound applies to at least $t/2$
sets. Allowing all $m$ values at every other coordinate gives
at most $m^d(B^{-2})^{t/2}$ vertices in this class. Summing over
the classes and using $|W_0|\ge m^{-1/2}|W|$ yields
\[
     \tfrac12 m^{d-2a-1/2}
         \le \tfrac12 |W_0|
         \le d^t m^d(B^{-2})^{t/2}
         =d^t m^{d-5a/2},
\]
where the equality uses $B=m^{1/(40a)}$ and $t=100a^2$.
This implies $m^{(a-1)/2}\le2d^t$, contradicting
$t\log d=o(\log m)$.
\end{proof}
\endgroup

\section*{Remark}
A slight modification of the proof of Theorem~\ref{thm:main}
shows that Conjecture~\ref{conj:eh} also fails for the cycle of length six.
Together with Corollary~\ref{cor:examples} and the known
results for shorter cycles, this shows that a cycle has the
\EH\ property if and only if its length is at most five.

We omit the proof for the six-cycle here. The formalizations in Lean~4
of both Theorem~\ref{thm:main} and the result for the six-cycle
are available at
\url{https://github.com/dct-cell/graph-theory-results/tree/main/erdos-hajnal/lean}.

\section*{Declaration of AI use}
The construction in this paper was developed by GPT-6.3 Astra under the authors' direction. 
ChatGPT was also used for proofreading and generating the Lean code.
The authors independently verified the proof and take full
responsibility for the content and correctness of the paper.

\end{document}